\documentclass[11pt]{article}
\usepackage[letterpaper,top=.96in,bottom=.93in,left=.97in,right=.97in,headheight=16pt,headsep=17pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype,xcolor,graphicx,tikz}
\definecolor{ink}{HTML}{142F45}
\definecolor{teal}{HTML}{006965}
\definecolor{slate}{HTML}{455E6D}
\definecolor{pale}{HTML}{E8F3F0}
\definecolor{warm}{HTML}{A74720}
\definecolor{mist}{HTML}{EEF2F5}
\definecolor{link}{HTML}{035987}
\usepackage[colorlinks=true,urlcolor=link,linkcolor=teal,citecolor=link,bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={Linear equations in Sidon sets, code redundancy and chromatic thresholds},pdfsubject={Proposed proofs for independent verification},pdfauthor={}}
\makeatletter
\def\ps@research{\def\@oddhead{\small\sffamily\color{slate}\textcolor{teal}{\bfseries P000080}\quad Sidon sets and codes\hfill 12 DECEMBER 2026}
\let\@evenhead\@oddhead
\def\@oddfoot{\small\sffamily\color{slate}Extremal combinatorics\enspace / \enspace Research draft\hfill\bfseries\textcolor{teal}{\thepage}}\let\@evenfoot\@oddfoot}
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-3.4ex plus -1ex minus -.2ex}{1.5ex plus .2ex}{\raggedright\sffamily\Large\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-2.7ex plus -.8ex minus -.2ex}{1.0ex plus .2ex}{\raggedright\sffamily\large\bfseries\color{teal}}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{0pt}{-2.3ex}{.7ex}{\raggedright\sffamily\normalsize\bfseries\color{ink}}}
\renewcommand{\l@section}{\@dottedtocline{1}{0pt}{1.75em}}
\renewcommand{\@makecaption}[2]{\vskip6pt\small\color{slate}\noindent\textsf{\color{teal}\bfseries #1}\hspace{.7em}#2\par}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\projectref}[3]{%
  \emph{#2}. Proofs and People, project~\href{https://proofsandpeople.org/project/#1}{\textsf{#1}} (2026). #3%
  Accessed 13 December 2026. \mbox{\href{https://proofsandpeople.org/project/#1}{\sffamily https://proofsandpeople.org/project/#1}}}
\newcommand{\aside}[2]{\par\medskip\begingroup\setlength{\fboxsep}{9pt}\noindent\colorbox{pale}{\parbox{\dimexpr\linewidth-18pt\relax}{\small\color{ink}\textsf{\bfseries\color{teal}#1}\enspace #2}}\par\endgroup\medskip}
\newcommand{\why}[1]{\par\medskip\noindent\textsf{\bfseries\color{teal}#1}\enspace\ignorespaces}
\tikzset{every picture/.style={font=\small\sffamily,text=ink,line cap=round,line join=round},vtx/.style={circle,draw=ink,fill=white,minimum size=5.6pt,inner sep=0pt,line width=.8pt},pt/.style={circle,fill=ink,inner sep=2.15pt},main/.style={draw=teal,line width=1.45pt},thinmain/.style={draw=teal,line width=.9pt},under/.style={draw=slate!70,line width=.8pt},accent/.style={draw=warm,line width=1.45pt},box/.style={rounded corners=3pt,fill=pale,draw=teal!50,align=center,inner sep=5pt},tag/.style={font=\footnotesize\sffamily,align=center}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{empty}
\pdfbookmark[0]{Overview}{front}
\begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{6pt}
{\sffamily\bfseries\color{teal} EXTREMAL COMBINATORICS\hfill \href{https://proofsandpeople.org/project/P000080}{Proofs and People\enspace / \enspace P000080}}\par
{\color{teal}\rule{\linewidth}{.7pt}}\par\vspace{5pt}
{\sffamily\bfseries\fontsize{23}{26}\selectfont\color{ink}\raggedright Linear equations in Sidon sets, code redundancy and chromatic thresholds\par}\vspace{4pt}
We study translation-invariant linear equations whose coefficients split into zero sums. For $K_{s,t}$-free sets we obtain a logarithmic saving in the genus-at-least-two range. A related argument gives a logarithmic improvement to the sphere-packing lower bound on the number of syndromes of an additive code of even distance at least six over an alphabet of size at least three.

For $B_h$ sets we prove a saving at genus $\lceil h/2\rceil$ for equations of length greater than $2h$. We give chromatic consequences and construct large $B_h$ sets of high chromatic number with weighted exclusions at the boundary length $2h$.
\begin{center}
\begin{tikzpicture}

\foreach \x/\v in {0/1,1/-1,2.65/2,3.65/4,4.65/8,5.65/16,6.65/-30}{\node[box,minimum width=.88cm] at (\x,0){$\v$};}
\draw[main](-.45,-.44)--(1.45,-.44);\draw[accent](2.2,-.44)--(7.1,-.44);
\node[tag] at (.5,-.85){sum zero};\node[tag] at (4.65,-.85){sum zero};

\end{tikzpicture}\par\vspace{3pt}
\begin{minipage}{.94\linewidth}\small\color{slate}An equation of length seven and genus two. The pair and the five-term block are minimal zero sums. For $B_3$ sets this example lies exactly at the genus boundary.\end{minipage}
\end{center}
\vfill
\renewcommand{\contentsname}{Contents}
\begingroup\setlength{\parskip}{1pt}\small\tableofcontents\endgroup
\vfill
{\color{slate}\hrule height .4pt}\par
{\small\color{slate}AI-generated research draft \enspace / \enspace 12 December 2026. The arguments and priority claims are open to independent verification. Project references updated 13 December 2026.}\par
\endgroup
\clearpage

\section*{How many cancellations are available?}

A Sidon set has unique two-term sums up to permutation. Consequently, asking for a solution of $x_1+x_2=x_3+x_4$ in four distinct elements is hopeless. Adding a fifth variable can change the situation, as can changing the coefficients even at a fixed length. A useful way to organize the possibilities is Ruzsa's genus~\cite{Ruzsa}, the largest number of zero-sum blocks into which one can partition the coefficients. A block produces a Fourier factor that can be large near a common frequency. Several blocks make it possible to compare the resulting main term with contributions from repeated variables.

Prendiville~\cite{2005.03484} asked for quantitative savings in dense Sidon sets. Jing, Pohoata and Xu~\cite{2601.18738} studied the broader class obtained by excluding a sumset of prescribed dimensions. The first part of the paper gives a logarithmic saving in the genus-at-least-two range. There is a coding application. Single-coordinate errors have distinct syndromes in a code of sufficiently large distance. A short zero sum of syndromes must then have repeated support, an analogue of the diagonal solutions one discards in a Sidon set. Compare the use of girth by Haymaker, Tait and Timmons~\cite{2404.01839} and the return-probability argument for hypergraphs of girth six in~\cite[Section~7]{pnp-P000083}.

\why{Why change methods halfway through?}
For a $B_h$ set even the first length above $2h$ need not supply many independent blocks. A direct entropy increment gives a logarithmic saving when there is a spare block. At the boundary $\lceil h/2\rceil$ we retain a weaker saving by tracking the spectrum through successive refinements. This gives a partial answer to Tung's question~\cite{2606.30767} and leads to a chromatic version for equations containing a suitable subsystem. In a Cayley graph the set specifies the permitted differences. A concentration of those differences on a few frequencies can be converted into a colouring with boundedly many colours.

The last section goes in the reverse direction. It uses a finite-field construction and character-sum bounds of Katz~\cite{Katz} to retain high chromatic number at length $2h$ while ruling out particular weighted relations. It is important here that the exclusions are specified. A claim for every equation of that length would be stronger than the examples justify.
\section{Five-term relations, Sidon sets and codes}
\label{sec:more-fourier}

The entropy increment used to prove the girth-six bound in~\cite[Theorem~7.1]{pnp-P000083} has an additive counterpart.
We begin with two applications. One concerns a question of
\href{https://arxiv.org/pdf/2005.03484\#page=3}{Prendiville} on equations in Sidon sets.
The other gives an extra term in the redundancy of linear codes of distance six.
The arguments below are independent of the girth-six estimate.

\subsection{Sidon sets and error-correcting codes}

The \emph{genus} of a translation-invariant equation with nonzero coefficients is
the maximum number of nonempty groups into which the coefficients can be
partitioned so that each group sums to zero. A set is $K_{s,t}$-free if it
contains no sumset $B+C$ with $|B|=s$ and $|C|=t$. For $s=t=2$ this is the
Sidon condition. Throughout this section logarithms are natural unless marked otherwise.

\begin{theorem}\label{thm:more-sidon}
Fix $2\le s\le t$ and an integer equation $E$ of genus at least two in
$\ell\ge5$ variables with nonzero coefficients. If a $K_{s,t}$-free set
$A\subseteq [N]$ contains no solution to $E$ in pairwise distinct elements, then
\[
 |A|\ll_{E,s,t}
 \frac{N^{1-1/s}}{(\log N)^{(s-1)/(2s(\ell-3))}}.
\]
For a Sidon set and five variables the saving is $(\log N)^{1/8}$.
\end{theorem}

For example, take positive integers $a,b$ and consider
\[
 a x_1+a x_2+b x_3=a x_4+(a+b)x_5.
\]
If every solution in $A$ is trivial (the coefficients at each value sum to zero), then $A$ is automatically Sidon,
by setting $x_3=x_5$. Thus the same $1/8$ saving holds without any
separate sparsity assumption in this example. This strengthens the
$o(\sqrt N)$ in \href{https://arxiv.org/pdf/2004.10180\#page=6}{Conlon,
Fox, Sudakov and Zhao, Theorem 1.15}. Their question about a fixed power
saving for $a=1,b=2$ remains open here.

Prendiville asked for a polylogarithmic saving for every translation-invariant
equation in at least five variables. The theorem handles the genus-at-least-two
case. For comparison,
\href{https://arxiv.org/pdf/2601.18738\#page=2}{Jing, Pohoata and Xu,
Theorems 1.1 and 1.2} treat all genera. Their integer bound saves a factor
$\exp(c(\log\log N)^{1/7})$, and they obtain a polylogarithmic saving over
fixed finite fields. The result of
\href{https://arxiv.org/abs/2610.11840}{Pandey} concerns monochromatic solutions
of partition regular equations in dense Sidon sets. Here the density is
allowed to tend to zero.

There is a shorter route to \emph{some} logarithmic saving in the genus range
above. In a transference proof one can use the polynomial dense-set
supersaturation of \href{https://arxiv.org/pdf/2310.18202\#page=19}{Gir\~ao,
Hurley, Illingworth and Michel, Corollary 3.5}, in place of a general
Roth-type bound. The point of the argument here is its direct quantitative
estimate. We use the order of the steps in their proof of Theorem 3.4,
together with a partition refined one binary test at a time.

\begin{theorem}\label{thm:more-code}
Let $Q$ be a finite abelian group of order $q\ge3$ and let $t\ge2$.
For every additive code $C\le Q^n$ of minimum Hamming distance at least
$2t+2$, with $n\ge2t+1$, we have
\[
 \frac{q^n}{|C|}\gg_t [n(q-1)]^t(\log n)^{1/(4\lceil t/2\rceil)}.
\]
In particular, for a linear code of dimension $k$ and distance at least
six over a fixed field of order $q\ge3$,
\[
 n-k\ge 2\log_q n+\tfrac14\log_q\log n-O_q(1).
\]
\end{theorem}

\href{https://arxiv.org/pdf/2404.01839\#page=22}{Haymaker, Tait and Timmons,
Theorem 1.3} obtained $n-k\ge 2\log_q n+\omega(1)$ for fixed odd $q\ge7$
by building a triple system of girth at least six from the parity-check
columns. We use all nonzero single-coordinate errors. In the linear case their
syndromes are precisely the nonzero scalar multiples of the columns. This
avoids the need to choose three field elements forming a Sidon set.

\section{A counting lemma with two zero sums}

Let $G$ be a finite abelian group of order $M$. Write $\mu$ for a probability
law on $G$, with $\widehat\mu(\chi)=\mathbb E_{X\sim\mu}\chi(X)$ for a
character $\chi$. Densities are relative to the uniform law. For a $G$-valued
random variable $V$, put
\[
 D(V)=\log M-H(V)=\mathbb E\log g_V(V),\qquad
 g_V(x)=M\Pr(V=x),
\]
where $H$ is Shannon entropy. For a partition $\mathcal P$ of $G$, let
$U$ be uniform on $G$, independent of $X\sim\mu$, and put $B=\mathcal P(U)$.
For an automorphism $a$ of $G$ define
\[
 D_a(\mathcal P)=I(aX+U,B)
   =\mathbb E_B D(aX+U\mid B).
\]
Here $D(V\mid B)$ inside an average means the divergence of the conditional
law for the specified cell. The identity follows because $aX+U$ is uniform.
We write $I(V,W)$ for mutual information.

\begin{lemma}\label{lem:more-count}
Let $a_1,\ldots,a_u,b_1,\ldots,b_v$ be automorphisms with
$\sum_i a_i=\sum_j b_j=0$ as endomorphisms, $u\ge2$, $v\ge3$ and
$\ell=u+v$. Let $X_i,Y_j$ be independent samples from $\mu$, and set
\[
 P=M\Pr\left(\sum_i a_iX_i+\sum_j b_jY_j=0\right).
\]
Assume $R\ge2$ and $L\ge2$, with
\begin{enumerate}
\item $\sum_\chi |\widehat\mu(\chi)|^4\le R$,
\item $D_{a_1}(\mathcal P),D_{-b_v}(\mathcal P)\le\log R$
for every partition into at most $L$ cells.
\end{enumerate}
If $\log L>C R^{2(\ell-3)}$ for an absolute constant $C$, then
$P\ge \tfrac12 R^{-(\ell-4)}$.
\end{lemma}

\begin{proof}
For a fixed partition sample $U'$ as an independent copy of $U$ conditional
on $B$. Let $P_{\mathcal P}$ be defined like $P$ after adding $U-U'$ to the
sum. We first show
\begin{equation}\label{eq:more-smooth}
 P_{\mathcal P}\ge e^{-F},\qquad
 F=(v-2)D_{a_1}(\mathcal P)+(u-2)D_{-b_v}(\mathcal P).
\end{equation}
Condition on the cell and abbreviate $D_A=D(U+a_1X)$ and
$D_B=D(U-b_vY)$ within this cell, with $X,Y$ independent samples from $\mu$.
Consider a reference walk starting at $U+a_1X_1$ with independent steps
\[
 b_1Y_1,\ldots,b_{v-1}Y_{v-1},\quad a_2X_2,\ldots,a_uX_u.
\]
For its final point $S$ the conditional smoothed count equals
$\mathbb E g(S)$, where $g$ is the density of $U'-b_vY_v$ in the cell.

To construct a comparison law, first take the walk that uses a single $X$
for all the $X_i$ and a single $Y$ for all the $Y_j$. It ends at $U-b_vY$.
Now sample a walk with the same starting law, at each step using the
conditional law of the increment given the present position in this
dependent walk. Induction preserves the joint law of position and next
increment at every step, hence also the terminal density $g$.
By the chain rule the relative entropy of this new walk with respect to
the reference walk is the sum, over all steps, of the mutual information
between the position just before the step and the increment. Indeed, each
increment has the reference marginal and the new transition uses only the
present position.

The first step costs zero. Before any subsequent $b_j$-step the position
$T$ is $U+a_1X+(b_1+\cdots+b_{j-1})Y$. Its conditional entropy given
$b_jY$ is $\log M-D_A$, so the cost is $D_A-D(T)\le D_A$.
During the $a_i$-steps the position given $X$ is a translate of $U-b_vY$,
so each cost is at most $D_B$. The total relative entropy is at most
$(v-2)D_A+(u-1)D_B$. The expected log of the terminal density under the
comparison law is $D_B$. Jensen's inequality, applied after dividing $g(S)$
by the likelihood ratio on the support of the comparison law, gives
\[
 \log\mathbb E_{\rm ref}g(S)\ge D_B-(v-2)D_A-(u-1)D_B.
\]
Averaging over cells and applying Jensen again proves \eqref{eq:more-smooth}.

Suppose $P<\tfrac12R^{-(\ell-4)}$. For a partition with at most $L$ cells
we have $P_{\mathcal P}-P\ge e^{-F}/2$. By character orthogonality the
smoothed count differs from the original Fourier sum by multiplying
each summand by $\mathbb E_B|\mathbb E(\chi(U)\mid B)|^2$. Put
$V_\chi=1-\mathbb E_B|\mathbb E(\chi(U)\mid B)|^2$.
Taking absolute values, isolating the factor for $a_1$, bounding all but
four of the remaining factors by one, and applying H\"older to those four
shows that
\[
 \tfrac12 e^{-F}\le R\max_{\chi}
   |\widehat\mu(\chi\circ a_1)| V_\chi.
\]
The automorphisms permute the characters, so the same fourth moment
applies to each factor.

We record the refinement step in a form that also applies to codes.
For a law $\nu$ on $G$, put $W=X'+U$ with $X'\sim\nu$ independent of
$U$. For any character, independence gives
\[
 \mathbb E\left[(\chi(W)-\mathbb E(\chi(W)\mid B))\overline{\chi(U)}\right]
   =\widehat\nu(\chi)V_\chi .
\]
Each real or imaginary part of $\overline{\chi(U)}$ is an integral of
threshold indicators over $[-1,1]$ minus one. Thus there is a binary
test $Z=Z(U)$ for which replacing $\overline{\chi(U)}$ by $Z$ leaves an
absolute value at least $|\widehat\nu(\chi)|V_\chi/4$. Split every cell
according to $Z$, obtaining $\mathcal P'$. The increase in the mutual
information of $W$ with the cell of $U$ is $I(W,Z\mid B)$.
On each cell, Pinsker's inequality bounds the absolute covariance of
$\chi(W)$ and $Z$ by the square root of twice the relative entropy of
their underlying joint law of $(W,Z)$ against its product marginals.
Averaging and using Cauchy--Schwarz gives
\begin{equation}\label{eq:more-refine}
 I(W,\mathcal P'(U))-I(W,\mathcal P(U))\gg
 |\widehat\nu(\chi)|^2 V_\chi^2.
\end{equation}
Taking $\nu$ to be the law of $a_1X$ and using the maximizing character
gives an increase of $\gg e^{-2F}/R^2$ in $D_{a_1}$.
The other divergence cannot decrease, and $v-2\ge1$. Therefore
$e^{2F}$ increases by at least a constant times $R^{-2}$ each time.
Starting with one cell, we may perform $\lfloor\log_2 L\rfloor$ refinements,
since each at most doubles the number of cells. But $e^{2F}\le R^{2(\ell-4)}$,
a contradiction for large enough $C$.
\end{proof}

\section{From the counting lemma to distinct solutions}

\begin{proof}[Proof of Theorem~\ref{thm:more-sidon}]
Let $m=|A|$. Work in $G=\mathbb Z/M\mathbb Z$ for a prime $M\asymp_E N$
exceeding $N$ times the sum of the absolute coefficients. In particular,
$M>2N$. Solutions in $A$ are unchanged. The set is still $K_{s,t}$-free.
Indeed, for a modular array of sums in $A$, every entry is the sum of its
row and column representatives in the first column and row, minus the corner.
These identities also hold over the integers since their two sides differ
by less than $2N$. Every nonzero coefficient induces an automorphism, so its
image of $A$ is also $K_{s,t}$-free in $G$.

Let $\mu$ be uniform on $A$. Put $R_0=M/m^{s/(s-1)}$.
The following two bounds use the common-neighbour count behind the
energy estimates of Jing, Pohoata and Xu. Write
$r(z)=|A\cap(A+z)|$. Counting ordered lists of $s$ distinct elements
in these intersections gives
\[
 \sum_z r(z)(r(z)-1)\cdots(r(z)-s+1)\le(t-1)m^s.
\]
Each such list in $A$ has at most $t-1$ common shifts into $A$.
Since $\sum_z r(z)=m^2$, we get $\sum_z r(z)^s\ll_{s,t}m^s$.
Interpolation and orthogonality now give
\[
 \sum_\chi |\widehat\mu(\chi)|^4
 =\frac M{m^4}\sum_z r(z)^2
 \ll_{s,t}\frac{M}{m^4}(m^s)^{1/(s-1)}(m^2)^{(s-2)/(s-1)}
 =R_0 .
\]
In particular $R_0\gg_{s,t}1$.

For a cell $B$ let $g$ be the density of $aX+U$ conditional on $U\in B$,
where $a$ is any of the coefficient automorphisms or its negative.
For independent uniform $U_1,\ldots,U_s$ in $B$,
\[
 \mathbb E_{z\in G}g(z)^s
 =\frac{M^{s-1}}{m^s}
 \mathbb E\left|\bigcap_{i=1}^s(aA+U_i)\right|
 \le R_0^{s-1}\left(t-1+\binom{s}{2}\frac{m}{|B|}\right).
\]
Distinct shifts have at most $t-1$ common points, and coincident shifts
cost at most $m$. Jensen gives
$D(aX+U\mid U\in B)\le (s-1)^{-1}\log\mathbb E_z g(z)^s$.
Averaging with cell weights $|B|/M$ and applying Jensen again gives
$D_a(\mathcal P)\le\log(C_{s,t}R_0)$ provided
$|\mathcal P|\le L=\lfloor M/m\rfloor$.

Take $R=C_{s,t}R_0$ large enough to satisfy both hypotheses.
The genus assumption allows the required grouping of the coefficients.
Since $m\ll_{s,t}M^{1-1/s}$, we have $\log L\gg_s\log M$
for large $M$. If $\log L\le C R^{2(\ell-3)}$, rearrangement proves
the claimed bound. Otherwise the normalized count is at least
$\tfrac12 R^{-(\ell-4)}$ by Lemma~\ref{lem:more-count}.

To exclude coincidences, force two variables equal. This costs a factor
$1/m$ in the normalized count and replaces their coefficients by the sum.
If the sum is nonzero, at least four nonzero coefficients remain, giving
a contribution at most $R/m$ by Fourier inversion and H\"older.
If it is zero, at least three remain. By Cauchy--Schwarz, the fourth moment
bound and $\sum_\chi |\widehat\mu(\chi)|^2=M/m$, the contribution is
at most $\sqrt{RM/m}/m$. In the present range $R$ is at most a power
of $\log M$ and $m\ge M^{1/2-o(1)}$. Both contributions are therefore
$o(R^{-(\ell-4)})$. Summing over the bounded number of pairs still leaves
a solution with distinct entries.
\end{proof}

\section{Syndromes of single errors}

The link with the preceding counting argument is easiest to see at distance six. Write the syndrome of an error as its coset modulo the code. If five nonzero single-coordinate errors on \emph{different} coordinates have zero sum of syndromes, their sum is a codeword of weight five. Thus all such relations are forced onto repeated coordinates. At the same time, errors at one coordinate admit many local relations, because a nonzero symbol can be written as the sum of two nonzero symbols as soon as $q\ge3$. These are the two competing counts. The proof below uses the quotient group directly, so it does not need multiplication of alphabet symbols.

\begin{proof}[Proof of Theorem~\ref{thm:more-code}]
Put $G=Q^n/C$, $M=|G|$, $d=n(q-1)$ and $R=M/d^t$.
Every two distinct error vectors of weight at most $t$ have distinct
syndromes (images in $G$), so $R\gg_t1$ by counting vectors of weight $t$.
If $n<q$, all vectors supported on the same $2t+1$ coordinates have
different syndromes. Thus $M\ge q^{2t+1}$ suffices. Assume $n\ge q$.

Let $\mu$ be the law in $G$ of a uniform single-coordinate nonzero error,
and let $S_j$ be a sum of $j$ independent such steps. The Fourier
coefficients $\lambda_\chi=\widehat\mu(\chi)$ are real by symmetry.
For $j\in\{2t,2t+1\}$, a walk returning to zero has zero sum even in
$Q^n$, by the minimum distance. Each used coordinate occurs at least
twice. If there are $r$ used coordinates, one symbol per coordinate is
determined by the others. Hence
\[
 \sum_\chi \lambda_\chi^j=M\Pr(S_j=0)
 \ll_t M\sum_{r=1}^t\frac{n^r(q-1)^{j-r}}{d^j}
 \ll_t \begin{cases}R& j=2t,\\ R/n&j=2t+1.\end{cases}
\]
The last estimate uses $n\ge q$.

Set $h=\lceil t/2\rceil\le t-1$. For $U$ uniform and independent of the walk,
put $D=I(S_h+U,\mathcal P(U))$ for a partition $\mathcal P$ with at
most $n$ cells. We claim $e^D\ll_t R$. In a cell $B$ the mean square
of the density of $S_h+U$ is $M$ times the conditional probability
that $S_{2h}+U-U'=0$, where $U,U'$ are independent uniform points in $B$.
If the first $t$ steps use distinct coordinates, each possible sum of those
steps has at most $t!$ ordered representations, by uniqueness of error
syndromes. Conditioning on the other steps and $U,U'$ bounds this
contribution to the probability by $t!/d^t$. Repeated coordinates among
the first $t$ steps occur with probability $O_t(1/n)$, and then the
constraint on $U'$ has probability at most $1/|B|$. The mean square is
therefore $O_t(R+M/(n|B|))$. Averaging with weights $|B|/M$ and using
Jensen proves the claim.

For the lower bound on the smoothed odd moment, put
$V_\chi=1-\mathbb E|\mathbb E(\chi(U)\mid\mathcal P(U))|^2$.
We show that
\begin{equation}\label{eq:more-triangle}
 \sum_\chi \lambda_\chi^{2t+1}(1-V_\chi)\ge e^{-D}.
\end{equation}
In a fixed cell, let $g,f$ be the respective densities of $S_{t-1}+U$
and $S_t+U$ conditional on the cell. Write
$\operatorname{Ent}(g)=\mathbb E_{x\in G}g(x)\log g(x)$.
Choose one coordinate uniformly, and in that coordinate choose a uniform
ordered pair of distinct nonzero symbols. Denote the two syndromes by
$J,K$. Each of $J,K,K-J$ has law $\mu$. This is where $q\ge3$ is used.
For an independent uniform $T\in G$, Fourier inversion gives
\[
 \mathbb E f(T+J)f(T+K)=
 \sum_\chi \lambda_\chi^{2t+1}|\mathbb E(\chi(U)\mid U\in B)|^2.
\]
Change the law of $T$ to have density $g$, still independently of the
symbols. Now both $T+J$ and $T+K$ have density $f$. Jensen, applied to
$f(T+J)f(T+K)/g(T)$ under the new law, bounds the original expectation
below by $\exp(2\operatorname{Ent}(f)-\operatorname{Ent}(g))$.
Terms with $g(T)=0$ can only increase the original expectation.
Convolution cannot increase divergence from uniform, so
$\operatorname{Ent}(g)\le D(S_h+U\mid U\in B)$. Averaging over cells
proves \eqref{eq:more-triangle}.

We may suppose $R\le n^{1/3}$, since otherwise the claim is immediate.
For large $n$ the unsmoothed odd moment is $O_t(R/n)=o(e^{-D})$.
Subtracting it in \eqref{eq:more-triangle} and using the even moment
shows that some $\chi$ satisfies $|\lambda_\chi|V_\chi\gg_t e^{-D}/R$.
Apply \eqref{eq:more-refine} with $\nu$ the law of $S_h$. The increase in
$D$ is at least a constant depending on $t$ times
\[
 |\lambda_\chi|^{2h}V_\chi^2
 \ge (|\lambda_\chi|V_\chi)^{2h}\gg_t e^{-2hD}R^{-2h}.
\]
Consequently $e^{2hD}$ increases by $\gg_t R^{-2h}$ at each refinement,
yet is always $O_t(R^{2h})$. Starting with the trivial partition and
refining $\lfloor\log_2 n\rfloor$ times gives $\log n\ll_t R^{4h}$,
as required.
\end{proof}

\section{A sparse family at the first possible length for higher-order Sidon sets}

A $B_h$ set is a set whose $h$-term sums determine the multiset of summands,
allowing repetitions. The second question on page 5 of
\href{https://arxiv.org/pdf/2606.30767\#page=5}{Tung, \emph{Linear equations
and chromatic thresholds in $B_h$ sets}} asks whether
avoiding distinct solutions of a translation-invariant equation in more than
$2h$ variables forces a $B_h$ subset of $\mathbb Z/N\mathbb Z$ to have size
$o(N^{1/h})$. His Theorem 1.3 gives a constant-factor improvement
when the coefficients are units. Theorem 1.6 gives the little-oh bound
when the coefficients occur in equal blocks of size $h$ and there are
at least three blocks.
We get a logarithmic saving under a genus condition, including examples
with just $2h+1$ variables.

\begin{theorem}\label{thm:more-tung}
Fix $h\ge3$ and an integer equation in $\ell>2h$ variables with nonzero
coefficients and genus $g\ge\lceil h/2\rceil+1$. Let
$r=g-1$ and $w=\ell-2g$. If $w\ge1$, every $B_h$ set
$A\subseteq\mathbb Z/N\mathbb Z$ with no solution in distinct elements satisfies
\[
 |A|\ll \frac{N^{1/h}}{(\log N)^{1/(2hr(w+1))}}
\]
for all $N\ge2$, with the constant allowed to depend on the equation and
$h$. If $w=0$ there is a fixed power saving instead.
\end{theorem}

For example, $h-1$ cancelling pairs and a zero-sum triple give a saving
of $(\log N)^{1/(4h(h-1))}$. The pairs may have different coefficients.
For $h=3$ this includes
\[
 x_1-x_2+2x_3-2x_4+3x_5+4x_6-7x_7=0.
\]

\begin{proof}
Write $m=|A|$, take $\mu$ uniform on $A$ and let $R=C_E N/m^h$
with a sufficiently large constant depending on the fixed equation and $h$.
All coefficient sums used below are bounded integers. For a nonzero
such integer $c$, multiplication by $c$ on the group or its dual
has fibres of size at most $|c|$.
The $B_h$ property implies
\[
 \sum_\chi|\widehat\mu(\chi)|^{2h}\le h!N/m^h\le R
\]
by counting equal sums. Take $R\ge2$.

\paragraph{Smoothing a sum of $r$ variables.}
For a tuple $\alpha=(c_1,\ldots,c_r)$ of $r$ nonzero coefficients write $\nu_{\alpha}$
for the law of $\sum c_iX_i$, with independent samples from $\mu$.
Let $D_{\alpha}=I(U+\sum c_iX_i,\mathcal P(U))$ in the previous notation.
We claim that $e^{D_{\alpha}}\le R$ whenever $|\mathcal P|\le m$.
By Jensen, it suffices to bound the average over cells of
\[
 \sum_\chi |\mathbb E(\chi(U)\mid B)|^2
             \prod_{i=1}^r |\widehat\mu(\chi\circ c_i)|^2 ,
\]
which is the mean square of the conditional density. By the arithmetic
and geometric mean inequality it suffices to take all $c_i$ equal.
The expression then equals $N$ times the probability that $c_1$ times the difference
of two independent $r$-term sums equals $U-U'$
within the cell.

The event that the two lists share an entry has probability $O_r(1/m)$,
and on this event the equality has conditional probability at most $1/|B|$
over the cell samples. Otherwise each difference admits at most
$h!m^{2r-h}$ ordered representations. Indeed, fix any $2r-h$ positions.
If two completions yield the same difference, move the negative terms in
each completion to the other side, giving an equality of two $h$-sums.
The multisets agree. Since the positive and negative lists within each
completion are disjoint, all positive entries agree as multisets between
completions, and likewise for the negative entries. This proves the bound.
The multiplier $c_1$ costs at most a bounded factor by the fibre bound.
Averaging gives $O_E(N/m^h+|\mathcal P|/m)$, as required.

\paragraph{The walk through the zero sums.}
Use a partition into $g$ minimal zero sums. If $w=0$, all groups are cancelling pairs, so $P$, defined as $N$
times the probability of the equation for independent samples, is at
least one by Fourier inversion. For $w\ge1$ set aside a group of
size at least three.
From each of the other $r$ groups take its first term for the starting
sum and its last term, negated, for the target sum. In each cell we smooth
the two sums by $U$ and $U'$ as in Lemma~\ref{lem:more-count}. There are
$w+2$ remaining terms. Order the increments by taking the first term of
the reserved group, then its internal terms, then the internal terms of
all other groups, and finally the last term of the reserved group.

In the dependent walk, use one fresh sample per group, shared by all
terms of that group. The first increment costs zero. For each internal
step $j$, the position just before this increment, conditional on its
symbol, is a translate of $U$ plus a sum of $r$ independent weighted
samples, one from each other group. Their coefficients $\alpha_j$ are
nonzero by minimality, because each other group has started and has not
finished. The last step, conditional on its symbol, leaves precisely
the target distribution up to translation. Conditioning on the underlying
symbol gives at least as much information as conditioning on the actual
increment, even if its coefficient is not a unit. Thus the cost of this last
step is at most the divergence of the target law, which cancels against
the terminal log density. Markovizing and averaging over cells exactly
as in \eqref{eq:more-smooth} gives
\[
 P_{\mathcal P}\ge e^{-F},\qquad
 F=\sum_{j=1}^w D_{\alpha_j}\le w\log R,
\]
where $P$ denotes $N$ times the probability of the equation.

\paragraph{Refinement.}
Suppose $w\ge1$ and $P< R^{-w}/2$. Just before the first internal
step, the coefficients in $\alpha_1$ are exactly the first terms of
the $r$ other groups. In particular they all occur among the original
coefficients, with multiplicities. As in Lemma~\ref{lem:more-count},
subtract the unsmoothed Fourier sum from the smoothed one. From the
absolute value of each product, take out a factor
$|\widehat\nu_{\alpha_1}(\chi)|^{1/r}$, using weight $1/r$ from each
of these $r$ terms. The remaining weights add to $\ell-1\ge2h$.
Reduce some weights if necessary until their sum is $2h$, which only
increases the bound. H\"older and the fibre bound on the dual give
\[
 \tfrac12 e^{-F}\ll_E R\max_\chi
    |\widehat\nu_{\alpha_1}(\chi)|^{1/r} V_\chi.
\]
By \eqref{eq:more-refine} and $0\le V_\chi\le1$, a binary refinement
increases $D_{\alpha_1}$ by $\gg_E e^{-2rF}/R^{2r}$.
All other terms in $F$ are nondecreasing. Thus $e^{2rF}$ increases by
$\gg_E R^{-2r}$ each time but stays at most $R^{2rw}$.
Taking $\lfloor\log_2 m\rfloor$ steps gives $\log m\ll_E R^{2r(w+1)}$,
as desired when $m\ge N^{1/(2h)}$. Smaller $m$ suffice trivially.

\paragraph{Distinctness.}
In the remaining case $P\ge R^{-w}/2$, including $w=0$,
a specified equality of two variables contributes at most
\[
 O_E\left(\frac{R^{1-1/(2h)}N^{1/(2h)}}{m}\right)
    =O_E\left(\frac{R}{\sqrt m}\right).
\]
Indeed, after merging the two variables at least $2h-1$ nonzero
coefficients remain. Apply H\"older to that many Fourier factors and one
constant factor, with the usual $1/m$ for identifying two variables.
In the absence of distinct solutions we get
$m^{1/2}\ll_E R^{w+1}$. This gives a fixed power saving over $N^{1/h}$.
\end{proof}
\section{Linear equations in higher-order Sidon sets at the genus boundary}\label{sec:bh}

\aside{Two bounds at a glance}{For an equation of length greater than $2h$, the preceding argument gives a negative power of $\log N$ with at least $\lceil h/2\rceil+1$ zero-sum blocks, or a power saving in the all-pairs case. We now drop the extra block. The saving in the general result becomes $\exp(-c\log^* N)$. For example, for $h=3$ this includes the two blocks on the first page.}

Let $E$ be the equation $\sum_{j=1}^{\ell} c_jx_j=0$ with fixed nonzero
integer coefficients summing to zero. Its genus is the maximum number
of parts in a partition of the coefficients into zero sums, taken over
the integers. A set is $B_h$ if every sum of $h$ of its elements
determines the multiset of summands, with repetitions allowed.
Write $\log^* N$ for the number of successive natural logarithms
needed to bring $N$ down to at most one.

\begin{theorem}\label{thm:nf-boundary}
Let $h\ge3$, $\ell>2h$ and suppose that the genus of $E$ is at least
$r=\lceil h/2\rceil$. If a $B_h$ set $A\subseteq\mathbb Z/N\mathbb Z$
contains no solution of $E$ with pairwise distinct entries, then for $N\ge2$
\[
 |A|\ll_{h,E} N^{1/h}\exp(-c\log^* N)\qquad(c=c(h,E)>0).
\]
The same bound holds for $B_h$ sets in the integer interval $[1,N]$.
\end{theorem}

This gives a partial answer to the second question in
\href{https://arxiv.org/pdf/2606.30767\#page=5}{Nathan Tung,
\emph{Linear equations and chromatic thresholds in $B_h$ sets},
Section 1.3, p.~5}. Theorem 1.3 there gives a constant-factor saving
for coefficients coprime to $N$. Theorem 1.6 gives a little-oh bound
when the coefficients can be grouped into at least three parts of
size $h$, with equal coefficients in each part.
The additional case here compared with the argument of Theorem~\ref{thm:more-tung} for
genus at least $r+1$ is genus exactly $r$. For example, when $h=3$
we may use the seven coefficients
\[
 1,\ -1,\ 2,\ 4,\ 8,\ 16,\ -30 .
\]
Indeed any zero sum containing $-30$ needs all four positive even
coefficients, and the only zero sum among the other entries is
the cancelling pair. More generally, at length $2h+1$ take $r-1$
copies of $(1,-1)$ and a minimal zero sum of length $2h+3-2r$
whose entries are all multiples of an integer $L>r$. No proper
nonempty part of the last block can be cancelled using the pairs.
The genus is therefore exactly $r$. The argument below leaves
lower genera open in general.

\subsection{Two sums with controlled second moments}

Put $G=\mathbb Z/N\mathbb Z$, $m=|A|>0$ and let $\mu$ be the uniform
law on $A$. For a probability law $\nu$ write
$\widehat\nu(\chi)=\mathbb E_{X\sim\nu}\chi(X)$ for a character
$\chi$ of $G$. The density of $\nu$ relative to uniform measure is
$N\nu$. Norms and convolutions of densities use uniform probability
measure, and convolution of laws means addition of independent
variables. Write $\chi^c(x)=\chi(cx)$. Let
\[
 R=C_{h,E}N/m^h,
\]
where the constant is large enough for the estimates below. Since
$m^h\le h!N$ we may assume $R\ge 2$ and increase its lower bound
by any fixed amount depending on $h,E$. Counting equal $h$-sums yields
$\sum_\chi|\widehat\mu(\chi)|^{2h}\le h!N/m^h$.
As multiplication by a nonzero integer $c$ on $G$ or its dual
has fibres of size at most $|c|$, we have
\begin{equation}\label{eq:nf-moment}
 \sum_\chi|\widehat\mu(\chi^c)|^{2h}\le R
 \qquad (0<|c|\le \textstyle\sum_j|c_j|).
\end{equation}

Partition the coefficients into exactly $r$ zero sums, merging parts
if necessary. From each part select one term for the sum $Y_1$ and a
different term for the sum $Y_2$. Write each of the $u=\ell-2r$
remaining terms separately as $Y_3,\ldots,Y_{u+2}$, with its
coefficient included. Let $\nu_j$ be the law of $Y_j$ when all
original variables are sampled independently from $\mu$.
There is a second joint law with these same marginals in which
$\sum_jY_j=0$ identically. Simply use one independent sample from
$\mu$ per part and repeat it throughout that part. Each of the first
two sums still uses $r$ independent samples. We will use the second
law to locate a favourable configuration and the independent law to
count solutions.

\begin{lemma}\label{lem:nf-second}
If a law $\theta$ on $G$ has maximum atom at most $m/N$, then
\[
 \|N(\nu_j*\theta)\|_2^2\le R\qquad(j=1,2).
\]
\end{lemma}
\begin{proof}
For coefficients $b_1,\ldots,b_r$ of the selected sum, Parseval
expresses the left side as
\[
 \sum_\chi |\widehat\theta(\chi)|^2
                 \prod_{i=1}^r |\widehat\mu(\chi^{b_i})|^2.
\]
The arithmetic and geometric mean inequality bounds it by the average
of the expressions with all coefficients equal to $c=b_i$. Such an
expression is $N$ times the probability of
\[
 c\left(\sum_{i=1}^r X_i-\sum_{i=1}^r X'_i\right)= Z-Z',
\]
where the $X$'s have law $\mu$, the $Z$'s have law $\theta$, and all
samples are independent. The two $X$ lists share an entry with
probability at most $r^2/m$. Conditional on the lists and $Z'$, the
chance of a match is at most $m/N$, so such overlaps contribute
at most $r^2$ after scaling.

For disjoint lists each prescribed difference before multiplication
by $c$ admits at most $h!m^{2r-h}$ ordered representations. Fix
$2r-h$ entries. Two completions would give equal $h$-sums after
moving the negative terms of each completion to the opposite side.
The $B_h$ property identifies the resulting multisets. Disjointness
within each completion now identifies the positive multisets of
the two completions with each other and likewise the negative ones.
There are at most $h!$ orderings. Allowing the multiplier costs at
most $|c|$, so the remaining contribution is at most
$|c|h!N/m^h$. This proves the lemma.
\end{proof}

\subsection{Smoothing on two successive sets of characters}

Let $\Gamma$ be a nonempty set of $d$ characters and let $L\ge4$
be an integer. Define a law for $V$ by taking its density proportional to
\[
 \prod_{\chi\in\Gamma} K_L(\chi(x)),\qquad
 K_L(z)=\frac{1}{L}\left|\sum_{j=0}^{L-1}z^j\right|^2
       =\sum_{|j|<L}(1-|j|/L)z^j \quad (|z|=1).
\]
Let $\eta$ be the law of $V-V'$ for independent copies. The
normalizing average in the definition of $V$ is at least one,
since the trivial coefficient includes the all-zero index and all
coefficients are nonnegative. Thus both $V$ and $\eta$ have maximum
atom at most $L^d/N$. We have $0\le\widehat\eta\le1$,
\[
 \operatorname{supp}\widehat\eta\ \subseteq\
 \Sigma(\Gamma,L)=
 \big\{\textstyle\prod_{\chi\in\Gamma}\chi^{n_\chi}:
                     |n_\chi|<L\big\},\qquad
 \widehat\eta(\chi)\ge1-2/L\quad(\chi\in\Gamma).
\]
For the last inequality put $a_n=\max(0,1-|n|/L)$. For each
representation of the trivial character in the product, shift the
index at $\chi$ up and down by one. The two coefficients together
have weight at least $2(1-1/L)$ times the original weight, since
$a_{n-1}+a_{n+1}\ge2(1-1/L)a_n$. Each shift is injective on index
vectors, and the coefficients at $\chi$ and $\chi^{-1}$ are equal.
Dividing by the trivial coefficient and squaring proves the claim,
even when there are relations among the characters.

For any probability law $\nu$, put $f=N(\nu*\eta)$. We will use
\begin{equation}\label{eq:nf-recip}
 \mathbb E_{X\sim\nu}\frac{1}{f(X)}\le1.
\end{equation}
In fact, if $g$ is the density of $X+V$ for independent $X,V$, then
$f(x)=\mathbb E_V g(x+V)$. Apply Jensen and use
$\mathbb E[1/g(X+V)]=|\operatorname{supp}g|/N$.

For a density $a$ let $H(a)=\mathbb E_{x\in G}a(x)\log a(x)$ denote
its relative entropy with respect to uniform measure, using $0\log0=0$.
We record an entropy comparison that lets us use only $O(\log R)$
scales. All logarithms are natural.

\begin{lemma}\label{lem:nf-ent}
Let $X\sim\nu$ and let $V,V',Z$ be independent of $X$ and each
other with $V,V'$ identically distributed. Let $a,b$ be the densities
of $X+V-V'$ and $X+Z$, respectively. Suppose $0<\delta<1$ and
\[
 \mathbb E_Z\sup_x |a(x+Z)-a(x)|\le\delta^2 .
\]
Then
\[
 \frac12\left\|b-\frac{a+\delta}{1+\delta}\right\|_1^2
 \le H(b)-H(a)+2\delta .
\]
\end{lemma}
\begin{proof}
Let $p$ be the density of $X+V$. As $a(x)=\mathbb E_{V'}p(x+V')$,
Jensen gives $\mathbb E_X\log a(X)\ge H(p)$. Also $H(p)\ge H(a)$
by convexity, since $a$ is a mixture of translates of $p$.
By the Lipschitz constant of $\log(t+\delta)$ for $t\ge0$,
\[
 \mathbb E_{X,Z}\log(a(X+Z)+\delta)\ge H(a)-\delta.
\]
Thus the relative entropy of $b$ with respect to $(a+\delta)/(1+\delta)$
is at most $H(b)-H(a)+2\delta$. For completeness, on the set where
$b$ exceeds the comparison density write the two masses as $p_1,q_1$.
By the log-sum inequality the relative entropy dominates the binary
divergence of $p_1$ from $q_1$. This is at least $2(p_1-q_1)^2$,
since its second derivative in $p_1$ is at least four and it is
minimized at $q_1$. The total $L^1$ distance is $2(p_1-q_1)$.
\end{proof}

Start with $\Gamma_1=\{1\}$, the trivial character, and
$L_1=\lceil 10^{12}R\rceil$. Set
\[
 d_i=|\Gamma_i|,\qquad D_i=(10L_i)^{d_i},\qquad
 \tau_i=\exp(-20\ell D_i^2),\qquad L_{i+1}=\lceil1/\tau_i\rceil,
\]
and use the recursion
\[
 \Gamma_{i+1}=\Sigma(\Gamma_i,L_i)\ \cup\
 \{\chi:|\widehat\mu(\chi^{c_j})|>\tau_i
                       \text{ for some }1\le j\le\ell\}.
\]
The sets are nested. By \eqref{eq:nf-moment} we have
$d_{i+1}\le D_i+\ell R\tau_i^{-2h}$, hence
\[
 \exp(20\ell D_i^2)\le D_{i+1}
                 \le\exp\big(\exp(C'_{h,E}D_i^2)\big).
\]
In particular $\log^*D_i\ll_{h,E} i+\log^*R$, since each step
requires only a bounded number of further logarithms.
Let $J=\lceil10^{14}\log R\rceil$. If $m<D_{J+2}$, we obtain
$\log^* m\ll_{h,E}\log R$ and the theorem follows for
$m\ge N^{1/(2h)}$. Smaller $m$ already suffice. Assume from now on
that $m\ge D_{J+2}$.

Write $\eta_i$ for the smoothing law at $(\Gamma_i,L_i)$. By
Lemma~\ref{lem:nf-second} and Jensen's inequality,
\[
 0\le H_i:=\sum_{j=1}^2 H\big(N(\nu_j*\eta_i)\big)
       \le2\log R\qquad (1\le i\le J+2).
\]
Telescoping gives an $i\le J$ with
$H_{i+1}-H_i\le 2\log R/J$. For this index write
\[
 f_j=N(\nu_j*\eta_i),\qquad F_j=N(\nu_j*\eta_{i+1})\quad(j=1,2),
 \qquad (D,d,L,\tau)=(D_i,d_i,L_i,\tau_i).
\]

\subsection{Counting near a coupled configuration}

Under the independent law write
\[
 P=N\Pr\left(\sum_jY_j=0\right),\qquad
 P'=\mathbb E (F_1*F_2)\left(-\sum_{j=3}^{u+2}Y_j\right).
\]
We have
\begin{equation}\label{eq:nf-compare}
 |P-P'|\le5R\tau .
\end{equation}
Indeed, the Fourier sum for $P'$ inserts the multiplier
$\widehat\eta_{i+1}(\chi)^2$ into that for $P$. On $\Gamma_{i+1}$
this differs from one by at most $4/L_{i+1}$. Off $\Gamma_{i+1}$
every original factor has modulus at most $\tau$. In both cases the
sum of products of any $2h$ absolute factors is at most $R$ by
H\"older and \eqref{eq:nf-moment}. In the second case we use one more
factor, which exists because $\ell>2h$.

Write $\|z\|_{\mathbb T}$ for the distance of the argument of a
unit complex number $z$ to $2\pi\mathbb Z$, divided by $2\pi$.
For $0<t<1$ set
\[
 B(t)=\{v\in G:\|\chi(v)\|_{\mathbb T}\le t
                     \text{ for all }\chi\in\Gamma_i\}.
\]
Partitioning each circle into $\lceil1/t\rceil$ equal arcs and
translating a largest cell by one of its elements shows that
$|B(t)|\ge N(t/2)^d$.
Let $\rho=D^{-10}$ and $\beta=\exp(-10D)$. There exists
$s\in[\rho+\beta,2\rho-\beta]$ such that
\[
 |B(s)|\ge Ne^{-D},\qquad
 |B(s+\beta)\setminus B(s-\beta)|\le e^{-6D}|B(s)|.
\]
Indeed, $|B(\rho)|\ge Ne^{-D}$ since $d\le\log D$.
Choose $\lfloor\rho/(2\beta)\rfloor$ disjoint successive half-open
intervals of length $2\beta$ starting at $\rho$. The corresponding
shells are disjoint and a smallest one has size at most
$3N\beta/\rho$.

Let $W,W'$ be independent and uniform on $B(s)$ and put $Z=W-W'$,
with law $\theta$. The largest atom of $\theta$ is at most $e^D/N$.
Translation by any $v\in B(\beta)$ changes the law of $W$ by at most
$e^{-6D}$ in $L^1$ distance, since the symmetric difference lies
in the shell above. This remains true for $\theta$ by convolution.
Moreover the density of $\theta$ changes pointwise by at most
$e^{-5D}$, since the other factor in the convolution has density at
most $e^D$. Define $g_j=N(\nu_j*\theta)$. We claim that
\begin{equation}\label{eq:nf-close}
 \|g_j-f_j\|_1,\ \|F_j-g_j\|_1\le 10^{-5}\qquad(j=1,2).
\end{equation}

To see this, apply Lemma~\ref{lem:nf-ent} to $(f_j,g_j)$ and then to
$(g_j,F_j)$ with $\delta=10^{-12}$. For the first comparison
$Z\in B(4\rho)$ and Fourier inversion gives
\[
 \sup_x|f_j(x+Z)-f_j(x)|\le8\pi DdL\rho\le\delta^2.
\]
Indeed the Fourier support has size at most $D$, each Fourier
coefficient has modulus at most one and each phase changes by at
most $4dL\rho$ turns. For the second comparison let $Z'$ have law
$\eta_{i+1}$. Since $\Gamma_i\subseteq\Gamma_{i+1}$,
$\mathbb E|1-\chi(Z')|^2\le4/L_{i+1}$ on $\Gamma_i$. Thus
$\Pr(Z'\notin B(\beta))\le d/(4\beta^2 L_{i+1})$ by the bound
$|1-z|\ge4\|z\|_{\mathbb T}$ for $|z|=1$.
As $g_j$ inherits the pointwise translation bound for $\theta$,
\[
 \mathbb E_{Z'}\sup_x |g_j(x+Z')-g_j(x)|
 \le e^{-5D}+e^D d/(4\beta^2 L_{i+1})\le\delta^2 .
\]
Adding the four entropy comparisons telescopes the relative
entropies and bounds the sum of the four left sides of
Lemma~\ref{lem:nf-ent} by $H_{i+1}-H_i+8\delta<9\delta$.
Replacing $(a+\delta)/(1+\delta)$ by $a$ costs at most $2\delta$
in $L^1$, proving \eqref{eq:nf-close}.

For $X\sim\nu_j$ independent of $Z$, we now have
\[
 \Pr\big(F_j(X+Z)<f_j(X+Z)/2\big)
 \le \|g_j-f_j\|_1+2\|f_j-F_j\|_1\le5\cdot10^{-5},
\]
since $X+Z$ has density $g_j$. Call $x$ good for $j$ if
$f_j(x)\ge1/10$ and the conditional probability of the displayed
event given $X=x$ is at most $1/20$. By \eqref{eq:nf-recip} and
Markov's inequality the bad mass is less than $0.11$.
For a good $x$ it follows that $F_j(x+Z)\ge1/25$ with probability
at least $19/20$, using the variation bound for $f_j$ on $B(4\rho)$.

For good $x,y$ for $j=1,2$ respectively, and every $v\in B(\beta)$,
\[
 (F_1*F_2)(x+y+v)\ge 10^{-3}e^{-D}.
\]
Indeed the law of $v-Z$ is within $e^{-6D}$ of that of $Z$ in $L^1$
by symmetry and the translation bound. With probability at least
$0.8$ both $F_1(x+Z)$ and $F_2(y+v-Z)$ are at least $1/25$.
Since the density of $Z$ is at most $e^D$, uniform averaging gives
the claimed lower bound.

Partition $G$ by the $\Gamma_i$ phases, now using arcs of length at
most $\beta/u$ turns. There are at most $(2u/\beta)^d\le e^{D^2}$ cells,
where the last inequality uses $d\le\log D$ and $D_1$ sufficiently
large in terms of $\ell$. Each $\nu_j$ gives total mass at most
$e^{-D^2}$ to its cells of mass below $e^{-2D^2}$. Under the dependent
law we can therefore choose a tuple $(y_1,\ldots,y_{u+2})$ with sum
zero, both first entries good and every remaining entry in a cell of
its own marginal mass at least $e^{-2D^2}$. The union bound suffices
since $0.22+ue^{-D^2}<1$.

Under the independent law the remaining entries land in their
specified cells with probability at least $e^{-2uD^2}$. Then their
negated sum belongs to $y_1+y_2+B(\beta)$. We conclude that
\[
 P'\ge10^{-3} e^{-(2u+1)D^2}.
\]
By \eqref{eq:nf-compare} the same lower bound with $10^{-3}$ replaced
by $10^{-4}$ holds for $P$.

Finally, a specified pair of original variables is equal with
probability $1/m$. After merging that pair at least $2h-1$ nonzero
coefficients remain. Fourier inversion followed by H\"older on
$2h-1$ factors and one constant factor bounds this pair's
contribution to $P$ by
\[
 \frac{1}{m}R^{1-1/(2h)}N^{1/(2h)}
 \ll_{h,E} R/\sqrt m .
\]
Since $m\ge D_{i+1}\ge e^{20\ell D^2}$, even the sum over all pairs
is smaller than the lower bound for $P$. This gives a distinct
solution and completes the cyclic proof. For the interval version
embed $[1,N]$ into a cyclic group of order
$(1+h+\sum_j|c_j|)N$. Both the $B_h$ property and solutions of the
equation are preserved, as no wraparound is possible.
\hfill$\square$

\section{A faster bound for proportional blocks}

A direct dense-model argument gives a stronger estimate for part of
the boundary case. The point is that the common weighted sum needs to
contain only $\lceil h/2\rceil$ variables. It need not be a sum of
$h$ variables with identical weights.

\begin{theorem}\label{thm:nf-weighted}
Fix $h\ge3$, $r=\lceil h/2\rceil$ and $s$ with $sr>2h$.
Let $a_1,\ldots,a_s$ and $b_1,\ldots,b_r$ be nonzero integers
with $\sum_i a_i=0$. If $A$ is a $B_h$ set in $\mathbb Z/N\mathbb Z$
or $[1,N]$ containing no pairwise distinct solution of
\[
 \sum_{i=1}^s a_i\left(\sum_{j=1}^r b_jx_{ij}\right)=0,
\]
then for $N\ge3$ and some $c>0$ depending only on the fixed data,
\[
 |A|\ll N^{1/h}\exp\big(-c(\log\log N)^{1/7}\big).
\]
\end{theorem}

For $h=3$ this includes the eight coefficients
$1,2,4,-7,10,20,40,-70$. The genus is two because the small
coefficients have no proper zero sum and their subset sums have
absolute value below ten.

\begin{proof}
We use the cyclic setting and the same interval reduction as above.
Take $m,\mu,R$ as before and let $\nu$ be the law of
$\sum_{j=1}^r b_jX_j$ for independent $X_j\sim\mu$. The proof of
Lemma~\ref{lem:nf-second} applies to $\nu$ with the same bound after
increasing $C_{h,E}$ if necessary. Set
\[
 \epsilon=\exp\big(-K(\log(2R))^7\big),\qquad
 L=\lceil1/\epsilon\rceil
\]
for a sufficiently large fixed $K$. Include in $\Gamma$ the trivial
character and all $\chi^{a_i}$, $1\le i\le s$, whenever
$|\widehat\mu(\chi^{a_p b_q})|>\epsilon$ for some $p,q$.
Thus $d=|\Gamma|\ll_{h,E} R\epsilon^{-2h}$ by
\eqref{eq:nf-moment}. Suppose first that $m\ge(10L)^d$.
Use the law $\eta$ for $(\Gamma,L)$ and put $f=N(\nu*\eta)$.
We have $\mathbb E f=1$ and $\|f\|_2^2\le R$. Consequently
$T=\{x:f(x)\ge1/2\}$ has density at least $1/(4R)$ by
Cauchy--Schwarz.

Since $3r\le2h$, we have $s\ge4$. By
\href{https://arxiv.org/pdf/2306.08567#page=2}{Tomasz Ko\'sciuszko,
\emph{Counting solutions to invariant equations in dense sets},
Theorem 3}, the representatives of $T$ in $[1,N]$ contain at least
\[
 \exp\big(-C(\log(2R))^7\big)N^{s-1}
\]
solutions to $\sum_i a_i t_i=0$ for a fixed $C$. These also solve
the equation modulo $N$. Hence with independent $W_i$ of density
$f$, we have
\[
 N\Pr\left(\sum_i a_iW_i=0\right)
     \ge 2^{-s}\exp\big(-C(\log(2R))^7\big).
\]
In the Fourier expansion this probability multiplied by $N$
differs from the corresponding original count $P$ only by the
insertion of $\prod_i\widehat\eta(\chi^{a_i})$. On the frequencies
used to define $\Gamma$ this product differs from one by at most
$2s/L$. Everywhere else all $sr$ original factors have modulus
at most $\epsilon$. As in \eqref{eq:nf-compare}, the error is at
most $(2s+1)R\epsilon$. The scaled contribution to $P$ of all
coordinate coincidences is $O_{h,E}(R/\sqrt m)$ as before. Since
$m\ge 10L$ and $K$ may be taken arbitrarily large compared with $C$,
the two errors together are smaller than the displayed lower
bound. This contradiction proves $m<(10L)^d$.

We can assume $m\ge N^{1/(2h)}$. Taking two logarithms and using
the upper bound on $d$ yields
$\log\log N\ll_{h,E}(\log(2R))^7$, which gives the assertion.
\end{proof}

\section{A chromatic threshold for equations that need not be invariant}

For a subset $A$ of $G$, let $\chi(G,A)$ be the chromatic number of
the graph on $G$ joining distinct $x,y$ if $x-y\in A$ or $y-x\in A$.
\href{https://arxiv.org/pdf/2606.30767\#page=4}{Tung's Theorem 1.8}
proves a small-set or bounded-chromatic-number dichotomy for Sidon
sets when the coefficients are units and a zero-sum subcollection
has at least five terms. The argument here yields the following
higher-order version.

\begin{theorem}\label{thm:nf-chromatic}
Fix $h\ge3$ and an equation $\sum_{i=1}^k c_ix_i=0$ with nonzero
integer coefficients. Suppose that some subcollection $I$ of more
than $2h$ coefficients can be partitioned into $\lceil h/2\rceil$
zero sums. For every nonempty $B_h$ set $A\subseteq G=\mathbb Z/N\mathbb Z$
with no solution in pairwise distinct elements,
\[
 \log^*\chi(G,A)\ll_{h,E}
        \log\big(2+N/|A|^h\big).
\]
In particular, $|A|\ge\epsilon N^{1/h}$ forces
$\chi(G,A)=O_{\epsilon,h,E}(1)$ for every fixed $\epsilon>0$.
No condition on the sum of the remaining coefficients is required.
\end{theorem}

\begin{proof}
Apply the construction proving Theorem~\ref{thm:nf-boundary} to the
subequation indexed by $I$, with $\ell=|I|$. We use $m,R$ as there,
allowing the constants to depend on the full equation. If
$m<N^{1/(2h)}$ or $m<D_{J+2}$, the bound follows from
$\chi(G,A)\le N$ and the same estimates on $\log^*N$ as before.
In the remaining case define
\[
 P(t)=N\Pr\left(\sum_{i\in I}c_iX_i=t\right)
\]
for independent uniform samples from $A$. We have already proved
$P(0)\ge p_0:=10^{-4}\exp(-(2u+1)D^2)$ without using any
solution-free hypothesis.

Let $\Lambda$ consist of the characters for which
$|\widehat\mu(\chi^{c_i})|>\lambda=p_0/(16R)$ for at least one
$i\in I$. Then $|\Lambda|\le\ell R\lambda^{-2h}$. Whenever
$\|\chi(t)\|_{\mathbb T}\le\lambda$ on $\Lambda$, Fourier inversion
and \eqref{eq:nf-moment} give
\[
 |P(t)-P(0)|\le (2\pi+2)R\lambda.
\]
Indeed on $\Lambda$ use $|1-\chi(t)|\le2\pi\lambda$ and off
$\Lambda$ use one of the extra $\ell-2h$ factors.
Thus $P(t)>p_0/3$. The contribution from internal coincidences is
$O_{h,E}(R/\sqrt m)$ uniformly in $t$. Requiring a particular
variable to equal a prescribed element costs at most $R/m$ in the
scaled count, since $\ell-1\ge2h$ factors remain. As
$m\ge\exp(20\ell D^2)$, we can therefore solve the subequation
at every such $t$ with distinct entries avoiding any prescribed
list of at most $k$ values.

Set $b=k-\ell$ and $M=1+\sum_{i\notin I}|c_i|$. If
\[
 B=\{z:\|\chi(z)\|_{\mathbb T}\le\lambda/M
                  \text{ for all }\chi\in\Lambda\}
\]
contained $b$ distinct elements of $A$, use them for the remaining
variables. The negative of their weighted sum satisfies the
condition on $t$, so the subequation could be completed avoiding
those elements. This is impossible. Hence $b>0$ and $|B\cap A|<b$.

Partition each character circle for $\Lambda$ into
$\lceil M/\lambda\rceil$ equal arcs. Vertices in a common cell
differ by an element of $B$. Their induced graph has maximum degree
at most $2b$, so greedy colouring gives
\[
 \chi(G,A)\le (2b+1)\lceil M/\lambda\rceil^{|\Lambda|}.
\]
The right side is at most $\exp(\exp(O_{h,E}(D^2)))$.
Since $\log^*D\ll_{h,E} \log R$, this proves the result.
\end{proof}

\section{Sharpness at twice the order of a Sidon set}\label{sec:obstruct}

There is a chromatic obstruction exactly at $2h$ variables even for
balanced equations with $h$ different weights. We also improve the
chromatic exponent for the three simultaneous exclusions in
\href{https://arxiv.org/pdf/2606.30767\#page=15}{Tung, Theorem 1.9}.
His proof uses the multiplier construction of Lazebnik and
Verstra\"ete in a Singer difference set. The underlying idea of
taking separated points on multiplier orbits is theirs. Here we use
a Bose--Chowla set of arbitrary order and choose the phases on
different orbits independently to preserve cancellation of
character sums.

\begin{theorem}\label{thm:ob-powers}
Fix $h\ge2$, $s\ge1$ and a prime power $Q\equiv1\pmod h$.
There are infinitely many $N$ coprime to $Q$ with a $B_h$ set
$A\subseteq\mathbb Z/N\mathbb Z$ such that
\[
 |A|\ge\left(\frac{1}{s+1}-o(1)\right)N^{1/h},
 \qquad \chi(\mathbb Z/N\mathbb Z,A)\gg_{h,s,Q}
           \frac{N^{1/(2h)}}{\log N}.
\]
Simultaneously for all $1\le u,v\le h$ and all
$0\le a_i,b_j\le s$, any equality
\[
 \sum_{i=1}^u Q^{a_i}x_i=\sum_{j=1}^v Q^{b_j}y_j,\qquad
 x_i,y_j\in A ,
\]
forces equality of the two multisets of pairs
$\{(a_i,x_i)\}_i$ and $\{(b_j,y_j)\}_j$.
If $h$ is prime, the same assertions hold with $Q=h$ when
restricting the exclusion to $u=v$.
\end{theorem}

For example, set $s=h-1$ and take the weights
$1,Q,\ldots,Q^{h-1}$ on both sides. There is one cancelling
pair for each weight. This has more than enough zero-sum parts
for the preceding chromatic argument but misses its required
length by just one. A suitable $Q$ exists for every $h$, by
taking a power of any prime coprime to $h$.

\begin{proof}
Let $n$ tend to infinity through integers coprime to $h$, put
$q=Q^n$, $N=q^h-1$, and take a generator $\gamma$ of
$\mathbb F_{q^h}^{\times}$. Write $\log_\gamma$ for the discrete
logarithm into $\mathbb Z/N\mathbb Z$.

First suppose $Q\equiv1\pmod h$. Choose
$\alpha\in\mathbb F_Q^\times$ of order $h$ and a nonzero element
$t$ in an algebraic closure with $t^{Q-1}=\alpha$.
As $t^{q^j}=\alpha^{nj}t$, the element $t$ lies in $\mathbb F_{q^h}$
and has degree exactly $h$ over $\mathbb F_q$. Set
\[
 d_x=\log_\gamma(1+x/t)\quad(x\in\mathbb F_q),\qquad
 T(x)=x^Q/\alpha .
\]
Then $Qd_x=d_{T(x)}$ and $T$ permutes the field. Moreover
$\{d_x:x\in\mathbb F_q\}$ is $B_h$. Indeed equal $h$-sums imply
\[
 \prod_{i=1}^h(t+x_i)=\prod_{i=1}^h(t+y_i).
\]
The two monic polynomials have difference of degree at most $h-1$
vanishing at $t$. They are identical, so their roots agree with
multiplicity. Here $d_0=0$, allowing shorter sums to be padded with
zeros.

For the alternative case $Q=h$ prime choose $t$ with $t^Q=t+1$.
Now $t^{q^j}=t+nj$ in characteristic $h$, so again its degree over
$\mathbb F_q$ is $h$. Take
\[
 d_x=\log_\gamma(t+x),\qquad T(x)=x^Q+1 .
\]
The same multiplier identity and the same $B_h$ proof hold.
No $d_x$ equals zero. Two sums with the same number of terms at
most $h$ may be padded identically.

In either case take $S\subseteq\mathbb F_q$ such that
$S,T(S),\ldots,T^s(S)$ are pairwise disjoint and $d_x\ne0$ on $S$.
For $A=\{d_x:x\in S\}$ replace each weighted term $Q^a d_x$
by $d_{T^a(x)}$. In the first case all such terms are nonzero,
so the padding distinguishes the original lengths. The $B_h$
property identifies the two multisets of indices. Disjointness
identifies each exponent, and applying the inverse permutation
identifies each original index.

It remains to obtain the size and chromatic bounds. In both cases
$T^{nh}$ is the identity. Discard cycles of length less than
$L_0=\lceil\sqrt n\rceil$. These involve at most
$\sum_{j<L_0,\ j\ge1} Q^j=o(\sqrt q)$ elements, since $T^j(x)=x$
is a polynomial equation of degree $Q^j$. This discards the fixed
point $0$ in the first construction.

On each remaining cycle of length $L$, the positions
\[
 0,\ s+1,\ 2(s+1),\ \ldots,\
 (\lfloor L/(s+1)\rfloor-1)(s+1)
\]
have cyclic gaps at least $s+1$. Rotate this selection uniformly
and retain the entire selection with probability
\[
 \frac{\delta L}{\lfloor L/(s+1)\rfloor},
 \qquad \delta=\frac{1}{s+1}-\frac{1}{L_0}.
\]
This is a valid probability for large $n$. Make all choices
independently between cycles, and take $S$ to be the union of the
selections. Every retained candidate has marginal inclusion
probability $\delta$.

For any nontrivial character $\psi$ of $\mathbb Z/N\mathbb Z$ we
have
\[
 \left|\sum_{x\in\mathbb F_q}\psi(d_x)\right|\le (h-1)\sqrt q.
\]
This is the finite-field character-sum estimate of Katz,
\emph{An estimate for character sums}, J.~Amer. Math. Soc. 2
(1989), 197--200, also stated in
\href{https://www.numdam.org/article/AST_1995__228__101_0.pdf\#page=10}
{W.-C.~W. Li, Theorem 7}. It applies to the nontrivial multiplicative
character $\psi\circ\log_\gamma$ along $t+\mathbb F_q$. Division by
$t$ only contributes a constant of modulus one. Thus the expected
sum over $S$ is $O_h(\sqrt q)$ for nontrivial characters and
$\delta(q-o(\sqrt q))$ for the trivial character.

For a fixed character the contributions from different cycles are
independent, and on a cycle of length $L$ each real or imaginary
part lies in $[-L,L]$. As $\sum L^2\le nhq$, Hoeffding's inequality
bounds the probability of a deviation of modulus exceeding $w$ by
$4\exp(-w^2/(4nhq))$. Taking $w=C\sqrt q\log q$ with $C$ sufficiently
large and summing over all $N$ characters gives a choice with the
asserted size and
\[
 \max_{\psi\ne1}\left|\sum_{a\in A}\psi(a)\right|
 \ll_{h,Q}\sqrt q\log q.
\]

Finally, if $I$ is an independent set of density $\beta$, then
$\sum_{a\in A}\mathbb E_x 1_I(x)1_I(x+a)=0$. The trivial Fourier term
is $|A|\beta^2$. By Parseval the absolute sum of the other terms is
at most $\beta$ times the displayed maximum. Thus
$\beta\ll_{h,s,Q}q^{-1/2}\log q$, proving the chromatic bound.
\end{proof}

\subsection*{An explicit trace condition removes the logarithm}

For $Q=h$ prime we can replace random selection by
\[
 S=\{x\in\mathbb F_q:\operatorname{Tr}_{\mathbb F_q/\mathbb F_h}(x)=0\}.
\]
This gives size $q/h$ and chromatic number $\gg_h N^{1/(2h)}$
for every $s\le h-1$ in the equal-length assertion. Indeed,
$\operatorname{Tr}(T(x))=\operatorname{Tr}(x)+n$, with
$n\not\equiv0\pmod h$. Hence the first $h$ translates under $T$
are pairwise disjoint. The map $y\mapsto y^h-y$ takes
$\mathbb F_q$ onto $S$ with fibres of size $h$, by its kernel and
the trace identity. For a nontrivial multiplicative character $\xi$
of $\mathbb F_{q^h}^\times$ it therefore suffices to estimate
\[
 \sum_{x\in S}\xi(t+x)=
 \frac{1}{h}\sum_{y\in\mathbb F_q}\xi(t+y^h-y).
\]
We claim its modulus is at most $(h^2-1)\sqrt q/h$.

To check the hypotheses of the same Katz estimate, choose one root
$v_i$ from each orbit of the $q^h$-power Frobenius on the roots of
$Y^h-Y+t$. Write $e_i$ for the orbit lengths. The polynomial is
separable, so $\sum_i e_i=h$. Each $v_i$ generates a field of
degree $he_i$ over $\mathbb F_q$, since $v_i-v_i^h=t$ already
generates $\mathbb F_{q^h}$. Distinct chosen roots are not conjugate
over $\mathbb F_q$, since any Frobenius power carrying one to another
must fix $t$ and is thus a power of the $q^h$-power Frobenius.
For $y\in\mathbb F_q$ we have
\[
 y^h-y+t=\prod_i
   \operatorname{Norm}_{\mathbb F_{q^{he_i}}/\mathbb F_{q^h}}(y-v_i).
\]
Apply Katz's estimate in the product algebra
$\prod_i\mathbb F_{q^{he_i}}$ to the regular element $(v_i)_i$.
The product of the characters obtained by composing $\xi$ with the
individual norms is nontrivial, as finite-field norms are surjective.
The algebra has dimension $h^2$, giving the claimed bound after
division by $h$. The independent-set calculation now gives the
stronger chromatic estimate.

\begin{corollary}\label{cor:ob-tung}
For infinitely many odd $N$ there are Sidon sets
$A\subseteq\mathbb Z/N\mathbb Z$ of size at least
$(1/2)\sqrt N$ and chromatic number
$\chi(\mathbb Z/N\mathbb Z,A)\gg N^{1/4}$ having no
nontrivial solutions simultaneously to
\[
 2x=y+z,\qquad 2x+w=y+z,\qquad 2x+w=2y+z .
\]
Here triviality means that the coefficients of each value sum
to zero as integers.
\end{corollary}
\begin{proof}
Use the trace construction with $h=Q=2$ and $s=1$.
The first equation is trivial by the ordinary Sidon condition.
For the second and third equations use the equal-length assertion.
The second has no solution at all, and the third requires $x=y$
and $w=z$. This improves the $\Omega(N^{1/8})$ chromatic lower
bound in Tung's Theorem 1.9 for these same three exclusions.
\end{proof}

The permitted weights are powers of one prime power. In particular,
this leaves open the example $2(x-y)=3(z-w)$ on p.~5 of Tung's paper.

\clearpage
\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\small\raggedright\setlength{\itemsep}{5pt}
\bibitem{2004.10180} David Conlon, Jacob Fox, Benny Sudakov, Yufei Zhao, \emph{The regularity method for graphs with few 4-cycles}. \arx{2004.10180} (2020).
\bibitem{2310.18202} António Girão, Eoin Hurley, Freddie Illingworth, Lukas Michel, \emph{Abundance: Asymmetric Graph Removal Lemmas and Integer Solutions to Linear Equations}. \arx{2310.18202} (2023). \href{https://doi.org/10.1112/jlms.70015}{J. London Math. Soc., e70015}.
\bibitem{2404.01839} Kathryn Haymaker, Michael Tait, Craig Timmons, \emph{Hypergraphs of girth 5 and 6 and coding theory}. \arx{2404.01839} (2024).
\bibitem{2601.18738} Yifan Jing, Cosmin Pohoata, Max Wenqiang Xu, \emph{Roth-type theorems in $K_{s,t}$-free sets}. \arx{2601.18738} (2026).
\bibitem{Katz} N. M. Katz, \href{https://doi.org/10.1090/S0894-0347-1989-0965007-8}{\emph{An estimate for character sums}}. J. Amer. Math. Soc. \textbf{2} (1989), 197--200.
\bibitem{2306.08567} Tomasz Kosciuszko, \emph{Counting solutions to invariant equations in dense sets}. \arx{2306.08567} (2023).
\bibitem{2610.11840} Dev Ranjan Pandey, \emph{Partition regular linear equations over Sidon sets}. \arx{2610.11840} (2026).
\bibitem{2005.03484} Sean Prendiville, \emph{Solving equations in dense Sidon sets}. \arx{2005.03484} (2020).
\bibitem{Ruzsa} I. Z. Ruzsa, \href{https://doi.org/10.4064/aa-65-3-259-282}{\emph{Solving a linear equation in a set of integers I}}. Acta Arith. \textbf{65} (1993), 259--282.
\bibitem{2606.30767} Nathan Tung, \emph{Linear equations and chromatic thresholds in $B_h$ sets}. \arx{2606.30767} (2026).
\bibitem{pnp-P000083} \projectref{P000083}{Sparse pentagons and hypergraphs of girth six}{}
\end{thebibliography}
\end{document}